\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\usepackage{amsthm,etoolbox}
\usepackage[T1]{fontenc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={The localization of fair 3-categories},pdfauthor={Zhenyu Sun}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\G}{\mathsf{GrayCat}}
\newcommand{\F}{\mathsf{Fair}_3}
\newcommand{\Lcat}{\mathcal L}
\newcommand{\Bcat}{\mathcal B}
\newcommand{\V}{\mathcal V}
\newcommand{\C}{\mathcal C}
\newcommand{\Q}{\mathcal Q}
\newcommand{\I}{\mathbb I}
\newcommand{\W}{\mathcal W}
\newcommand{\TC}{\mathsf{2Cat}}
\newcommand{\Set}{\mathsf{Set}}
\newcommand{\Alg}{\operatorname{Alg}}
\newcommand{\nuAlg}{\operatorname{Alg}^{\mathrm{nu}}}
\newcommand{\quAlg}{\operatorname{Alg}^{\mathrm{qu}}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Fun}{\operatorname{Fun}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\loc}{\operatorname{Loc}}
\newcommand{\Obj}{\operatorname{Ob}}
\newcommand{\otg}{\otimes_{\mathrm{Gr}}}
\newcommand{\bgp}{\mathbin{\boxtimes}}
\newcommand{\st}{\mathbin{\,;\,}}
\newcommand{\one}{\mathbf 1}
\newcommand{\hcat}{\mathrm h_1}
\newcommand{\tri}{\mathrm{tri}}
\newcommand{\SC}{\mathsf{SC}}
\newcommand{\GC}{\mathsf{GC}}

\title{The localization of fair 3-categories}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that the positive-diagram functor from Gray-categories to Kock's fair $3$-categories induces an equivalence of $\infty$-categorical localizations at triequivalences and equimorphisms. We use strict maps throughout. The comparison also holds for each fixed object set. Decorated planar diagrams rectify the inner units, and exchanges of independent boxes encode Gray interchange. In each fibre the outer unit presentations form a single arrow of nonunital algebras in a monoidal category of matrices. The two unit actions recover quasi-units. Every square of presentations preserves them. After passage to unital algebras the source is initial, so target evaluation preserves derived mapping spaces.
\end{abstract}

\begingroup
\small
\makeatletter
\patchcmd{\l@section}{1.0em}{0.45em}{}{}
\makeatother
\linespread{0.92}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

Consider a family of witnesses for an identity, indexed by the positive integers. Suppose that any two witnesses are uniquely isomorphic and that multiplying witnesses adds their indices. Choosing a single witness compatibly with multiplication would require a positive integer~$n$ with~$n+n=n$. In a fair category such families occur even when all the cells they represent are strict identities. A strict map must say what it does to the witnesses. How much of this extra information survives in the space of maps after localization?

Simpson asked whether strict composition together with weak units can recover the localization of weak higher categories~\cite[\S7, Conjecture 2]{Sim}. Kock's fair categories give a recursive formulation in which the unit data are part of a diagram satisfying strict Segal conditions~\cite[\S4.23]{Kock}. In dimension two, Paoli compared the ordinary localizations of fair categories, weakly globular double categories and Tamsamani categories~\cite[Theorem 10.4 and Corollary 10.5]{Paoli}. In dimension three, the positive diagrams of~\cite{Sun} give a fair presentation of each Gray-category. Two questions remain. Does every fair $3$-category admit such a presentation up to equimorphism? Do these presentations recover the entire mapping spaces?

Let~$\F$ denote Kock's recursive category with natural transformations as morphisms and equimorphisms~$W_{\mathrm{fair}}$ as weak equivalences. Let~$\G$ denote Gray-categories with strict Gray-functors and triequivalences~$\tri$. We use the Gray tensor with invertible interchangers. Write~$\loc$ for $\infty$-categorical localization.

\begin{theorem}\label{main}
The positive-diagram functor~$K:\G\to\F$ preserves object sets and object functions. It takes triequivalences to equimorphisms and induces an equivalence
\begin{equation*}
 \G[\tri^{-1}]\xrightarrow{\ \simeq\ }\F[W_{\mathrm{fair}}^{-1}]\,.
\end{equation*}
For any set~$O$, first restrict both categories to objects with object set~$O$ and maps inducing~$\id_O$. Then~$K_O$ induces an equivalence after inverting the local equivalences.
\end{theorem}

More explicitly, every fair $3$-category~$X$ is connected to some~$KG_X$ by a zigzag of equimorphisms fixing the objects of~$X$. For any Gray-categories~$G,H$ the canonical map
\begin{equation*}
 \Map_{\loc\G}(G,H)\longrightarrow\Map_{\loc\F}(KG,KH)
\end{equation*}
is an equivalence of spaces. Taking homotopy categories gives the ordinary localization statement. Corollary~\ref{tams} relates the result to Tamsamani $3$-categories via iterated enrichment.

\paragraph{Two kinds of coherence.}
A fair $3$-category has weak units at two levels. The unit for stacking $2$-cells acts on an ordinary category. Its action is fully faithful, so cancellation determines the comparison isomorphisms uniquely. The unit for composing $1$-cells acts on a whole hom object, itself a fair $2$-category. Here the action has higher coherence that we must retain. We separate the two problems by factoring the comparison through a diagram of strict relative functors
\begin{equation}\label{route}
 \F\xleftarrow{\ i\ }\Lcat\xrightarrow{\ b\ }\Bcat\xleftarrow{\ j\ }\G\,.
\end{equation}
In~$\Lcat$ only the outer units are weak. In~$\Bcat$ their multiplication and the composition of homs use the Gray tensor. Section~\ref{data} specifies these relative categories.

Sections~\ref{inner} and~\ref{gray} construct inverses to~$i$ and~$b$ up to natural zigzags of weak equivalences. Both use the sorting rule of Section~\ref{diags}. For~$i$ the comparisons arise by deleting idle rows, while for~$b$ they are Gray interchangers. Writing~$S$ for the inverse construction for~$b$, we obtain~$K=iSj$.

For~$j$ we fix the object set and express composition as matrix multiplication. Sections~\ref{rect} and~\ref{outer} identify the localized unit presentations with arrows whose sources become initial under the quasi-unit theorem. The key point is that a square of presentations forces the map on targets to preserve the recovered unit. Finally, Section~\ref{vary} reduces the change of object set to the question of which objects are represented up to equivalence.

\section{Fair categories and their maps}\label{data}

We use small sets and categories in a fixed universe and form localizations in a larger one. We suppress the canonical associativity and unit isomorphisms of the enriching tensor. Products of cells are written in execution order, except that~$\beta\circ\alpha$ denotes the ordinary composite of arrows, with~$\alpha$ first.

\subsection{The two levels of units}

For the cartesian enrichments used here, a fair category with object set~$O$ is described by an associative family~$A$ and a family of semigroup maps~$d_x$. The structure maps are
\begin{equation}\label{data-maps}
 A_{xy}\times A_{yz}\longrightarrow A_{xz}\,,\qquad
 U_x\times U_x\longrightarrow U_x\,,\qquad d_x:U_x\longrightarrow A_{xx}\,.
\end{equation}
Both multiplications are strictly associative. We call~$U_x$ the unit presentation at~$x$ and require the maps
\begin{equation}\label{tests}
 U_x\longrightarrow\one\,,\qquad
 U_x\times A_{xy}\longrightarrow A_{xy}\,,\qquad
 A_{xy}\times U_y\longrightarrow A_{xy}
\end{equation}
to be weak equivalences. The two actions use~$d$ followed by multiplication. The multiplication of~$U_x$ is then a weak equivalence by comparison with~$\one$, the terminal object. A morphism consists of a function on objects and maps on both families preserving~\eqref{data-maps} strictly.

Kock indexes his diagrams by the opposite of the category of coloured semi-ordinals~\cite[\S\S3.2--3.4, 4.3--4.5, 4.8--4.9]{Kock}. A map of semi-ordinals is injective on vertices, so each source edge spans a nonempty target interval. The strict Segal isomorphisms express the value on a coloured semi-ordinal as the product over its consecutive edges with endpoints matched. The two endpoint maps on the coloured edges agree, so these edges give the family~$U_x$. To reconstruct the diagram, multiply along the interval belonging to each edge of the source ordinal. Use~$d$ on coloured factors when the source edge is uncoloured. Associativity and multiplicativity of~$d$ give functoriality. The two endpoint maps on units, the two actions and the unit multiplication generate the vertical maps under concatenation and composition. This gives exactly~\eqref{tests}. The Segal isomorphisms are natural in strict maps, so this change of description is an equivalence of categories.

At the first level we use ordinary categories with equivalences. Kock's equivalence between fair categories in sets and ordinary categories preserves the discrete objects, sums, products and pullbacks over discrete objects, and identifies the equimorphisms~\cite[\S\S4.12--4.17]{Kock}. It can therefore be used inside the recursion.

For a fair $2$-category~$C$, write~$C(f,g)$ for its hom category and~$V_f$ for the unit presentation at~$f$. There is exactly one arrow between any two objects of the nonempty category~$V_f$, since~$V_f\to\one$ is an equivalence. Write~$\bar v$ for the image of~$v\in V_f$ in~$C(f,f)$. The category~$\hcat C$ has the objects of~$C$ and the isomorphism classes of objects of~$C(f,g)$ as its hom sets. The common class of the~$\bar v$ is idempotent, and its translations are bijective by~\eqref{tests}. It is thus the identity at~$f$. Put
\begin{equation*}
 \tau C=\Obj(\hcat C)/{\cong}\,.
\end{equation*}
A fair $2$-functor is a weak equivalence if it induces equivalences of hom categories and is essentially surjective on~$\hcat$. For a strict $2$-category with singleton unit presentations these are exactly the biequivalences.

Such maps induce equivalences on~$\hcat$. To prove two-out-of-three, only one case needs transport. Given~$F:C\to C'$ and~$G:C'\to C''$, suppose~$F$ and~$GF$ are weak equivalences. The local test for~$G$ holds on pairs~$(Ff,Fg)$ by two-out-of-three in ordinary categories. For~$y,z$ in~$C'$, represent isomorphisms~$Ff\to y$ and~$z\to Fg$ in~$\hcat C'$ by arrows. Whiskering with them gives an equivalence~$C'(y,z)\to C'(Ff,Fg)$. In fact, whiskering back with representatives of their inverses gives composites naturally isomorphic to whiskering by unit witnesses, which are equivalences by~\eqref{tests}. The same holds for their images under~$G$. Strict commutation with whiskering proves the local test at~$(y,z)$.

In~$\F$ both~$A_{xy}$ and~$U_x$ are fair $2$-categories. Each object~$f$ of either one has its own unit presentation~$V_f$, an ordinary category. We call the~$V_f$ the \emph{inner} unit presentations and the~$U_x$ the \emph{outer} unit presentations.

\paragraph{A weak equivalence with no strict section.}
Take a fair $2$-category~$C$ with one object~$f$, terminal hom category and~$V_f$ the indiscrete groupoid on the positive integers under addition. Its map to the hom category is constant. The map~$C\to\one$ is a weak equivalence, but a strict section would select a positive integer~$n$ with~$n+n=n$. To see the same obstruction inside a fair $3$-category, take a single outer object, put~$A=U=C$ and~$d=\id$, and use addition on witnesses for both outer products. Commutativity of addition makes these products strict fair maps, and all the tests follow by comparison with~$\one$. Although~$U$ has just one object, the inner witnesses obstruct a strict section of the map to the terminal fair $3$-category. The identity and doubling act differently on the witnesses and agree on all underlying cells. After localization they are homotopic, since postcomposition with the projection to~$\one$ identifies them and induces an equivalence of mapping spaces.

\subsection{Two intermediate categories}

In~$\Lcat$ we use~\eqref{data-maps} and~\eqref{tests} in the category~$\TC$ of strict $2$-categories and strict $2$-functors, with biequivalences. The functor~$i:\Lcat\to\F$ gives each hom and each outer unit presentation its singleton inner units. In~$\Bcat$ we use the pseudo Gray tensor~$\otg$ in place of every outer binary product in~\eqref{data-maps} and~\eqref{tests}. In particular, the interchangers are invertible. The natural projection
\begin{equation}\label{grayprojection}
 q_{X,Y}:X\otg Y\longrightarrow X\times Y
\end{equation}
is bijective on objects, an equivalence on hom categories and compatible with associativity and units~\cite[Propositions 3.12, 3.15 and Theorem 3.16]{BG}. Precomposition with~$q$ defines~$b:\Lcat\to\Bcat$. It also follows by naturality of~$q$ that~$\otg$ preserves biequivalences in each variable. The functor~$j:\G\to\Bcat$ assigns~$U_x=\one$ with~$d_x$ selecting the strict identity.

In each case the ordinary category~$\hcat A$ has objects~$O$ and hom sets~$\tau A_{xy}$. For Gray composition use the bijection on equivalence classes induced by~\eqref{grayprojection}. The common class of the images of the objects of~$U_x$ is again an idempotent acting by bijections. A map is a \emph{local equivalence} if each hom map is a weak equivalence in the enriching category. It is a weak equivalence if, in addition, it is essentially surjective on~$\hcat$. The maps on~$U_x$ are automatically weak equivalences by comparison with~$\one$. These are Kock's recursive tests for~$\F$~\cite[\S\S4.14--4.17, 4.22--4.23]{Kock} and the triequivalence tests on~$\G$.

We shall compare functors over sets by natural transformations that are local equivalences over identity object functions. The local test transfers across their naturality squares by two-out-of-three in the enriching category. Applying~$\hcat$ gives natural isomorphisms, so essential surjectivity transfers as well.

\section{Positive diagrams}\label{diags}

Both comparisons with~$\Lcat$ in~\eqref{route} use diagrams of boxes on wires, as in~\cite[\S\S3--4]{Sun}. A history records the order in which the boxes were applied. A diagram forgets the order of independent boxes. To evaluate it we choose a normal history. Stacking two normal histories can destroy normality, so we need a comparison independent of how we sort the stack.

\subsection{Sorting histories}

A wire has specified endpoints in~$O$. A word is a nonempty composable list of wires. A box replaces a nonempty consecutive word by a nonempty parallel word. A box occurrence records the box, including its label, and the number of wires on its left, called its offset. A history consists of an input word and a finite sequence of legal occurrences, possibly empty. Two successive occurrences are independent when the second acts wholly to the left or wholly to the right of the output of the first. They can then be exchanged, adjusting offsets to keep each occurrence on its own wires.

Write~$R\st T$ for stacking in execution order and~$R\bgp T$ for juxtaposition, executing the left history first. A diagram~$[R]$ is a history modulo exchanges. Both operations descend and are associative. Empty histories are stacking identities, and moving a whole block of occurrences past an independent block gives strict interchange on diagrams. We use no empty word, even for an endomorphism.

\begin{lemma}[Sorting]\label{sort}
Orient exchanges so that the left occurrence comes first. Every diagram~$P$ has a unique normal history~$N_P$. Suppose each exchange is evaluated by an isomorphism, with the inverse assigned to the reverse exchange. If separate exchanges commute and the two ways of reversing three independent occurrences agree, the comparison between any two histories of~$P$ is independent of the path.
\end{lemma}

\begin{proof}
Write~$m_a,n_a$ for the input and output widths of~$a$. The rule is
\begin{equation*}
 (a,i)(b,j)\longrightarrow (b,j)(a,i+n_b-m_b)
 \qquad\text{if } j+m_b\leq i\,.
\end{equation*}
It strictly decreases the vector of offsets in lexicographic order since~$m_b>0$. For a fixed number of occurrences the lexicographic order on vectors of nonnegative offsets is well founded, so reduction terminates. Separate reductions commute since each preserves the boundary words of its two rows. If two reductions overlap, the third occurrence lies to the left of the second, which lies to the left of the first. The input interval of the third was untouched by both preceding occurrences. The three supports are therefore disjoint, and both three-step reductions give the same order with the same offsets.

Induct on the offset vector. Two first steps have a common descendant by the preceding diamonds. The induction hypothesis at both successors gives the same normal history and, under the stated assumptions, the same comparison to it. For any single exchange the comparison is consequently the map to normal form followed by the inverse map from normal form. The intermediate maps cancel along every path.
\end{proof}

Adding idle wires on either side preserves the reduction rule. Also~$N_P\bgp N_Q$ is already normal, since an adjacent pair at the join is in left-to-right order. In contrast, the stack~$N_P\st N_Q$ may require sorting.

\subsection{Transport of top cells}

In the applications, words are $1$-cells, diagrams are $2$-cells and~$E(P)$ denotes the evaluation of~$N_P$. For diagrams~$P,P'$ with the same boundary words, a $3$-cell from~$P$ to~$P'$ is an arrow~$E(P)\to E(P')$ in the appropriate hom category. Assume both products of evaluations are functorial on top cells and strictly associative, with invertible comparisons
\begin{equation}\label{comparisons}
 c_{P,Q}: E(P)\st E(Q)\longrightarrow E(P\st Q)\,,\qquad
 d_{P,Q}: E(P)\bgp E(Q)\longrightarrow E(P\bgp Q)\,.
\end{equation}
For~$\diamond$ equal to stacking or juxtaposition let~$k$ denote~$c$ or~$d$, respectively. Define the product of~$\gamma:P\to P'$ and~$\eta:Q\to Q'$ by
\begin{equation}\label{transport}
 \gamma\diamond_{\mathrm{new}}\eta
   = k_{P',Q'}\circ(\gamma\diamond\eta)\circ k_{P,Q}^{-1}\,.
\end{equation}
This preserves composition and identities of $3$-cells. For a triple the intermediate inverse pairs cancel. The two resulting conjugations agree if the two pastings of comparisons from the product of three evaluations to the evaluation of the product agree. For strictly interchanging products the same argument on a rectangle reduces interchange to
\begin{equation}\label{rectangle}
 c_{P\bgp Q,R\bgp T}\circ(d_{P,Q}\st d_{R,T})
  =d_{P\st R,Q\st T}\circ(c_{P,R}\bgp c_{Q,T})\,.
\end{equation}
When the comparisons with an empty history are natural unitors, their naturality gives the strict stacking identity laws in~\eqref{transport}. In Section~\ref{gray} the original juxtaposition has a compositor. We will see precisely where it enters~\eqref{rectangle}.

\section{Rectifying the inner units}\label{inner}

We first construct~$D$ on an associative family~$A$ of fair $2$-categories without outer units. A wire is a pair~$(f,v)$ with~$f$ an object of~$A_{xy}$ and~$v$ an object of~$V_f$. Every such pair is allowed. For a word~$p$ write~$|p|$ for the product of its underlying letters, and~$v_p\in V_{|p|}$ for the product of the decorations. The latter product exists because outer multiplication is a strict fair map. Set~$I_p=\bar v_p$. Thus~$I_{pq}=I_p\bgp I_q$ for concatenated words. The empty history on~$p$ will evaluate to~$I_p$.

\subsection{Deleting idle factors}

We recall the cancellation argument for weak units~\cite[\S5.6]{Kock}, keeping track of its behaviour under strict maps. For~$I=\bar v$ let~$\mu:I\st I\to I$ be the image of the unique arrow~$vv\to v$. Left whiskering by~$I$ is the composite of inclusion at~$v$ into~$V_f\times A_{xy}(f,g)$ and the fair action. Both are equivalences. Right whiskering is an equivalence for the same reason. Full faithfulness therefore determines unique natural isomorphisms
\begin{equation}\label{unitors}
 \begin{aligned}
  \lambda_a &: I\st a\longrightarrow a\,, & I\st\lambda_a&=\mu\st a\,,\\
  \rho_b &: b\st I\longrightarrow b\,, & \rho_b\st I&=b\st\mu\,.
 \end{aligned}
\end{equation}
We suppress identity $3$-cells in products. The arrows~$I\st\mu$ and~$\mu\st I$ agree since the corresponding arrows in~$V_f$ agree. Hence~$\lambda_I=\rho_I=\mu$. Cancelling a whiskering in~\eqref{unitors} gives~$\lambda_{a\st b}=\lambda_a\st b$ and~$\rho_{a\st b}=a\st\rho_b$ whenever defined. Finally, functoriality gives
\begin{equation*}
 (\rho_b\st a)\circ(b\st I\st\lambda_a)
   =(b\st\lambda_a)\circ(\rho_b\st I\st a)\,.
\end{equation*}
The two factors applied first are both~$b\st\mu\st a$. Cancelling them gives the triangle~$\rho_b\st a=b\st\lambda_a$.

\begin{lemma}[Deletion]\label{delete}
Consider a nonempty stack with a decorated word at every interface. A marked entry at~$p$ runs from~$p$ to~$p$ and denotes~$I_p$. There is a canonical isomorphism to the stack with the marked entries removed, retaining one~$I_p$ if all are marked. It is natural in the unmarked entries and compatible with grouping consecutive entries, strict fair maps and simultaneous deletion in a horizontal product.
\end{lemma}

\begin{proof}
Remove a marked entry against a neighbour by~\eqref{unitors}. A pair of marked entries contracts by~$\mu$ to a marked one. All other contractions have unmarked result, even if its label happens to be a unit. The choice of neighbour is immaterial by the triangle. Disjoint contractions commute. For a triple with two adjacent marked entries, the two reductions agree by~\eqref{unitors} and~$\lambda_I=\rho_I=\mu$. For a triple with marked ends and unmarked middle they agree by naturality of one unitor with respect to the other. These exhaust the overlaps, so induction on length proves independence. The product identities for~$\lambda$ and~$\rho$ allow grouping of unmarked blocks as well.

Naturality holds at every contraction. A strict fair map carries the defining equations to those for the image witness, so uniqueness gives preservation of the unitors. In a product they are computed componentwise. Applying the strict outer multiplication to this product proves the assertion about simultaneous deletion.
\end{proof}

\subsection{Evaluation in strips}

A box from~$p$ to~$q$ is labelled by an object~$a$ of~$A_{xy}(|p|,|q|)$. Evaluate a row by juxtaposing its label with the witnesses~$I$ on the idle subwords to its left and right, omitting absent subwords. Write~$e(R)$ for the stack of these rows and put~$e(\varnothing_p)=I_p$. Denote by~$c^0_{R,T}:e(R)\st e(T)\to e(R\st T)$ the identity for two nonempty histories and the deletion comparison otherwise.

A decomposition into strips partitions every frontier into consecutive nonempty subwords. Each occurrence acts inside one strip and leaves the others unchanged. The width of an active strip may vary. Write~$R_i$ for the history in the $i$th strip, with all other occurrences omitted.

\begin{lemma}[Strip comparisons]\label{strip}
Every such decomposition gives a canonical isomorphism
\begin{equation*}
 r_R:e(R)\longrightarrow e(R_1)\bgp\cdots\bgp e(R_k)\,.
\end{equation*}
It is transitive under refinement and compatible with cutting the history into consecutive time intervals. Exchanges can be evaluated so that~$r_R$ carries exchanges across strips to identities and exchanges within a strip to their evaluations in that strip. These evaluations satisfy the hypotheses of Lemma~\ref{sort}.
\end{lemma}

\begin{proof}
For a nonempty history, factor each row into the indicated strips, marking the entries of the inactive strips. Strict interchange rewrites the stack as a horizontal product of columns. Delete the marked entries in each column using Lemma~\ref{delete}. When the entire history is empty use the identity, by~$I_{pq}=I_p\bgp I_q$.

If a block of strips is idle in a row, deletion in the block is simultaneous deletion in its columns. This proves transitivity, including the case of a block that is always idle. To cut in time, first delete within each interval and then contract the idle intervals that remain. By the grouping property this is the original deletion. Explicitly, with strict interchange understood,
\begin{equation}\label{cut}
 r_{R\st T}\circ c^0_{R,T}
 =\left(\mathop{\boxtimes}_i c^0_{R_i,T_i}\right)\circ(r_R\st r_T)\,.
\end{equation}
If an interval is empty this is naturality of a unitor, using simultaneous deletion.

For an exchange of adjacent independent occurrences, take the two active regions and any nonempty gaps and exterior regions as strips in those two rows. Contract both orders to the same strip product. The exchange is the first contraction followed by the inverse of the second, whiskered by the other rows if present. For instance, the two orders of boxes~$a:p\to p'$ and~$b:q\to q'$ both contract to~$a\bgp b$. In the left-first order the contraction is
\begin{equation*}
 (a\bgp I_q)\st(I_{p'}\bgp b)
  =(a\st I_{p'})\bgp(I_q\st b)
  \xrightarrow{\ \rho_a\bgp\lambda_b\ } a\bgp b\,.
\end{equation*}
In the other order it is~$\lambda_a\bgp\rho_b$. This also explains why the exchange need not evaluate to an identity.

Refinement makes the construction independent of subdivisions of idle regions. For occurrences in different strips, refinement down to their supports gives the same contraction from either order after the exchange. For occurrences within one strip, this calculation takes place there, and the other strips undergo identical deletions. Equation~\eqref{cut} carries both assertions to longer histories. Separate exchanges commute by functoriality. For three disjoint occurrences use the three supports and their gaps as strips throughout the three rows. Every exchange preserves the common contraction, so both ways of reversing the order agree.
\end{proof}

Set~$E(P)=e(N_P)$ and let~$n_R:e(R)\to E([R])$ be the sorting isomorphism. Define the comparisons in~\eqref{comparisons} by
\begin{equation*}
 c_{P,Q}=n_{N_P\st N_Q}\circ c^0_{N_P,N_Q}\,,\qquad
 d_{P,Q}=r_{N_P\bgp N_Q}^{-1}\,.
\end{equation*}
The stacking associativity diagram commutes by grouping deletions and sorting first in sublists. More explicitly, one can first apply~$c^0$ to the entire triple and then sort. Sorting in the first two or last two lists first gives the same map by Lemma~\ref{sort} and naturality of~$c^0$. Juxtaposition associativity is precisely transitivity under strip refinement.

For the rectangle let~$L=N_P\bgp N_Q$, $L'=N_R\bgp N_T$ and~$H=L\st L'$. Cutting~$H$ between its two rows of histories gives~\eqref{cut}. By Lemma~\ref{strip}, moving~$N_R$ past~$N_Q$ preserves the strip contraction, and sorting in the two columns intertwines it with the two column sorts. Consequently
\begin{equation*}
 n_H\circ c^0_{L,L'}\circ(d_{P,Q}\st d_{R,T})
 = d_{P\st R,Q\st T}\circ(c_{P,R}\bgp c_{Q,T})\,,
\end{equation*}
which is~\eqref{rectangle}, including empty lists. Thus the decorated words, diagrams and transported $3$-cells form an associative family~$DA$ of strict $2$-categories. The identity at a word is its empty history. All formulas commute with strict maps, which relabel the wires and boxes without changing their positions.

\subsection{Two strict projections}

Evaluation preserves products up to the isomorphisms~\eqref{comparisons}. To obtain strict maps in both directions out of a common source we keep a diagram, a label and an isomorphism relating them. Let~$PA$ have the words of~$DA$. A $2$-cell from~$p$ to~$q$ is a triple
\begin{equation*}
 (P,a,\theta)\,,\qquad \theta:a\xrightarrow{\ \cong\ } E(P)
 \quad\text{in } A_{xy}(|p|,|q|)\,.
\end{equation*}
Here~$P$ must have the specified decorated boundaries~$p,q$. A $3$-cell to~$(P',a',\theta')$ is any arrow~$\gamma:a\to a'$. For either product of triples use the products on the first two components and the comparison~$k_{P,Q}\circ(\theta\diamond\psi)$ on the third. Use the products of~$A$ on $3$-cells. The two associativity laws and~\eqref{rectangle} give strict associativity and interchange on triples. There are strict projections
\begin{equation}\label{proj}
 A\xleftarrow{\ l\ } PA\xrightarrow{\ r\ } iDA\,.
\end{equation}
On words~$l$ is evaluation and~$r$ is the identity. On triples they retain~$a$ and~$P$, respectively. On top cells they give~$\gamma$ and~$\theta'\circ\gamma\circ\theta^{-1}$. Strictness of~$r$ follows from~\eqref{transport}.

At~$p$ take the entire category~$V_{|p|}$ as the inner unit presentation of~$PA$, with map
\begin{equation*}
 v\longmapsto(\varnothing_p,\bar v,\overline{v\to v_p})\,.
\end{equation*}
On arrows take their original images. This is multiplicative since~$c_{\varnothing_p,\varnothing_p}=\mu_{v_p}$ and both comparisons from a product witness to~$v_p$ come from the unique arrow in~$V_{|p|}$. Juxtaposition of empty histories has identity comparison, so outer multiplication preserves these presentations strictly. On witnesses~$l$ is the identity and~$r$ the unique map to a singleton. Conjugation takes each witness arrow to an identity by uniqueness in~$V_{|p|}$.

For fixed words both projections induce equivalences on the categories of $2$-cells. They are fully faithful by definition and by conjugation, respectively. A single box lifts any~$a$, and~$(P,E(P),\id)$ lifts any~$P$. The action squares for~$l$ now show that the inner unit actions of~$PA$ are equivalences. Every~$f$ has a one-letter lift since~$V_f$ is nonempty. Thus~\eqref{proj} consists of local equivalences.

\begin{proposition}\label{local}
The relative functors~$i:\Lcat\to\F$ and~$D:\F\to\Lcat$ induce mutually inverse equivalences on localizations, also for each fixed object set.
\end{proposition}

\begin{proof}
Apply the constructions to~$A$ and separately to each~$U_x$ regarded as a one-object associative family. The map~$d_x$ relabels wires, decorations and boxes, giving~$Pd_x$ and~$Dd_x$ compatible with~\eqref{proj}. No injectivity is needed. The comparisons on~$U_x$ show that the new unit presentations remain equivalent to~$\one$. The outer action squares for~$l$ and then~$r$ show that both actions remain weak equivalences, by preservation under products and two-out-of-three. This gives natural local equivalences~$\id_{\F}\leftarrow P\to iD$ fixing objects.

For~$iA$ with~$A$ in~$\Lcat$ the decorations are unique. All idle rows are strict identities and the deletion and sorting maps are identities. Evaluation thus gives a strict natural local equivalence~$DiA\to A$, including on the outer unit presentations. The naturality squares show that the constructions preserve local equivalences and weak equivalences. The zigzags therefore give the claimed inverses.
\end{proof}

\section{From Gray composition to cartesian composition}\label{gray}

For a Gray-enriched family the inner identities are already strict. The two orders of independent boxes now differ by a Gray interchanger. Keeping the order gives a strict evaluation map, while forgetting it gives a cartesian composition. We use both descriptions to compare the relative categories.

\begin{proposition}\label{grayprop}
There is a relative functor~$S:\Bcat\to\Lcat$ and there are natural local equivalences over identity object functions
\begin{equation}\label{grayzig}
 \id_{\Bcat}\longleftarrow H\longrightarrow bS\,,\qquad
 Sb\longrightarrow\id_{\Lcat}\,.
\end{equation}
In particular~$b$ and~$S$ induce inverse equivalences on localizations, also for each fixed object set.
\end{proposition}

\subsection{Coherence before multiplication}

Write~$M$ for the cubical pseudofunctor of a Gray multiplication. We execute the left arrow first, using the symmetric counterpart of the convention in~\cite[Definition 3.6 and Proposition 3.9]{BG}. Thus the compositor
\begin{equation}\label{chi}
 \chi_{a,b;c,d}:M(a,b)\st M(c,d)\longrightarrow M(a\st c,b\st d)
\end{equation}
moves~$c$ past~$b$ and is an identity if either of these is an identity.

To compare several swaps, work first in the tensor product of the strips on which they act. For each~$k\geq 1$ the iterated projection
\begin{equation*}
 X_1\otg\cdots\otg X_k\longrightarrow X_1\times\cdots\times X_k
\end{equation*}
is locally fully faithful. Indeed it factors as a succession of maps~\eqref{grayprojection} and cartesian products of such maps with identities. Two execution orders with the same coordinate paths therefore admit a unique $2$-cell over the identity between their composites. It is invertible.

Take one tensor factor for each strip, keeping the strip boundaries fixed throughout the comparison. A whole history in a strip gives a path in that factor, even when a box changes the number of wires. Each elementary exchange between strips projects to the identity on the coordinate paths. The composite that moves one history past another and the single interchanger of their composite paths thus agree \emph{before} we multiply the factors. The same argument with three strips gives the braid relation.

Grouping consecutive strips respects the projection by monoidal compatibility of~$q$. Multiplication within each block respects the exchange by naturality. Likewise the two bracketings of the left-first cubical section on three variables agree under the Gray associator. They have the same ordered coordinate arrows, and the images of $2$-cells and the compositors agree by local full faithfulness of the projection. Applying the strict enriched multiplication gives equality of the iterates of~$M$ as pseudofunctors.

\subsection{Ordered histories and their quotient}

\begin{proof}[Proof of Proposition~\ref{grayprop}]
For the moment omit the outer units. Use positive words in the $1$-cells of~$A$ with no decoration. A box is labelled by any $2$-cell between the evaluations of its boundary words. In~$HA$ take ordered histories as $2$-cells. Evaluate a row by padding with strict identity $2$-cells and evaluate a history~$R$ by stacking, with the empty history sent to a strict identity. For histories~$R,T$ with the same input and output words, the $3$-cells~$R\to T$ are the $3$-cells~$e(R)\to e(T)$ in~$A$. Composition inside each hom $2$-category uses concatenation of histories and the corresponding products of labels.

The left-first multiplication of histories satisfies
\begin{equation*}
 e(R\bgp T)=M(e(R),e(T))\,,
\end{equation*}
since whiskering on either side is strict. Use~$M$ on $3$-cells and~\eqref{chi} as the label of the compositor. This gives a cubical pseudofunctor. When~$b$ or~$c$ is empty the required strict equalities are equalities of lists. Evaluation detects the equations on parallel top cells by definition. It also preserves the binary product and its compositor on the nose. The cubical universal property therefore gives a strict $2$-functor out of the Gray tensor for which the binary multiplication square with evaluation commutes strictly.

To check associativity on the triple tensor, first consider its single-coordinate arrows. These generate the underlying category~\cite[Proposition 3.5]{BG}, and both bracketings pad each such history by the same words. The two images of any top cell are now parallel. Applying the binary multiplication square twice reduces their equality under evaluation to associativity in~$A$. This proves enriched associativity and makes evaluation~$HA\to A$ a strict enriched map.

In~$SA$ take diagrams as $2$-cells. Label each exchange by the corresponding Gray interchanger, whiskered by the surrounding rows and wires. The tensor argument above supplies the diamonds of Lemma~\ref{sort}. Let~$n_R:e(R)\to E([R])$ be the sorting comparison. Use~\eqref{transport} for stacking with~$c_{P,Q}=n_{N_P\st N_Q}$ and use~$M$ on top cells for juxtaposition, since~$E(P\bgp Q)=M(E(P),E(Q))$. Sorting in the two sublists first gives
\begin{equation}\label{sortblocks}
 n_{R\st T}=c_{[R],[T]}\circ(n_R\st n_T)\,,\qquad
 n_{R\bgp T}=M(n_R,n_T)\,.
\end{equation}
Thus stacking is associative and unital. Juxtaposition is associative by the equality of the iterates of~$M$.

For four diagrams the rectangle now reads
\begin{equation}\label{grayrect}
 c_{P\bgp Q,R\bgp T}
 =M(c_{P,R},c_{Q,T})\circ\chi_{E(P),E(Q);E(R),E(T)}\,.
\end{equation}
Indeed, move the lower left list past the upper right list and then sort in each column. The block exchange has label~\eqref{chi}, also for an empty list. In the product of four $3$-cells, substituting~\eqref{grayrect} at the two boundaries in~\eqref{transport} conjugates the rowwise product by the two compositors. By naturality of~$\chi$ this is exactly the columnwise product. Thus juxtaposition is a strict $2$-functor on the cartesian product.

The second map from~$HA$ takes~$R$ to~$[R]$ and~$\gamma:R\to T$ to~$n_T\circ\gamma\circ n_R^{-1}$. It preserves both products by~\eqref{sortblocks}. For a block exchange between arbitrary lists the same first move as in~\eqref{grayrect} is available before sorting either list. Hence~$n_{\mathrm{source}}=n_{\mathrm{target}}\circ\chi$ for its label~$\chi$. The map sends the compositor to an identity, as required for a strict map~$HA\to bSA$.

Both maps are local biequivalences. Evaluation has one-letter and one-box lifts. The quotient fixes words and every diagram has a representative history. For fixed boundary histories both maps are bijective on $3$-cells, the second by conjugation. In particular an interchanger can map to an identity without violating full faithfulness, since its source and target histories may differ.

Apply the same constructions to each~$U_x$ and use strict relabelling along~$d_x$. A box remains a box even when its label maps to an identity. All comparisons are natural, and the action squares transfer the tests by two-out-of-three since~$\otg$ preserves biequivalences. For~$SA$ the cartesian actions are biequivalences because their composites with~\eqref{grayprojection} are. When the input is~$bA$, all interchanger labels are identities, so evaluation descends to a strict local equivalence~$SbA\to A$ on homs and unit presentations. This gives~\eqref{grayzig} and proves preservation of the two equivalence tests.
\end{proof}

For~$jG$ the presentation at~$x$ is terminal. In~$SjG$ it has as objects the positive powers of a single wire. Every box between powers is labelled by the unique $2$-cell, and there is exactly one $3$-cell between any two parallel diagrams. Its map to~$(SjG)_{xx}$ labels the wire by~$1_x$. Thus~$K=iSj$ realizes the positive diagrams of~\cite[\S\S3--4, 6]{Sun} with the left-first convention.

\section{Algebras on a fixed object set}\label{rect}

It remains to compare~$\G$ with~$\Bcat$. Fix a set~$O$, possibly empty. In the fibre over~$O$ all maps fix the objects, so weak equivalences are precisely local equivalences. The hom family is now a matrix, and composition is a map out of a matrix product. This lets us view a Gray-category as a unital algebra and an outer unit presentation as an arrow of nonunital algebras. We need to pass both descriptions through localization compatibly with forgetting units.

\subsection{Matrix multiplication}

Let~$\V$ be~$\TC$ with Lack's model structure and the pseudo Gray tensor. We use the corrected generating trivial cofibrations, in particular the inclusion into the walking adjoint equivalence~\cite[Theorem 4]{LackB}. The weak equivalences are the biequivalences, all objects are fibrant, and the model category is combinatorial, proper and symmetric monoidal closed with cofibrant unit. It satisfies the monoid axiom~\cite[Theorems 3.3, 4.8, 6.3, 7.5 and 7.7]{Lack2}. Indeed, the underlying category is locally presentable since strict $2$-categories are models of a finite limit theory. The tensor preserves weak equivalences on arbitrary inputs by~\eqref{grayprojection}. Small coproducts are disjoint unions and also preserve weak equivalences.

Put~$\C=\loc\V$. On~$\Q_O(\V)=\V^{O\times O}$ use the multiplication and unit
\begin{equation}\label{matrix}
 (X\star Y)_{xz}=\coprod_{y\in O}X_{xy}\otg Y_{yz}\,,\qquad
 (\I_O)_{xy}=\begin{cases}\one&x=y\,,\\ \varnothing&x\ne y\,.\end{cases}
\end{equation}
The same formula in~$\C$ gives the monoidal $\infty$-category~$\Q=\Q_O(\C)$ obtained by entrywise localization. Indeed, the underlying localization is the functor category on the discrete set~$O\times O$~\cite[Proposition 1.3.4.25]{HA}. The formula descends by monoidal localization~\cite[Proposition 4.1.7.4]{HA}, since it is homotopical in each variable. Coproducts and tensors compute their derived operations by comparison with cofibrant replacements. The tensor of~$\C$ preserves colimits separately by the derived adjunctions, so~$\star$ does too. We write~$\I=\I_O$.

Let~$\SC_O$ and~$\GC_O$ denote the categories of strict nonunital and unital associative algebras in~$\Q_O(\V)$, respectively. The first consists of Gray-enriched semicategories on~$O$. The second is precisely the fibre~$\G_O$, so we write~$\GC_O=\G_O$. Use~$\nuAlg$ and~$\Alg$ for nonunital and unital associative algebras in a monoidal $\infty$-category. We pass freely between the associative operad and the planar~$A_\infty$ description by~\cite[Propositions 4.1.3.19 and 4.1.3.21]{HA}. Both comparisons are induced by the same cut functor, restricted to injective ordinal maps in the nonunital case, so they commute with forgetting units.

\begin{proposition}\label{monadic}
With entrywise weak equivalences the canonical comparisons
\begin{equation*}
 \loc\SC_O\longrightarrow\nuAlg(\Q)\,,\qquad
 \loc\GC_O\longrightarrow\Alg(\Q)
\end{equation*}
are equivalences. They commute with forgetting units and carry the strict unit arrow~$\I\to A$ to the unit arrow of the corresponding algebra, also after forgetting units.
\end{proposition}

We give a common proof for the two choices of arity, following the monadic argument of~\cite[Proposition 5.2]{Haug} and~\cite[Theorem 4.10]{HaugOp}. The point of treating both choices together is that an outer witness is multiplicative before a unit has been recovered.

\subsection{Attaching new arrows}

The free algebra monads on graphs are
\begin{equation}\label{free}
 T_+(X)=\coprod_{m\geq 1} X^{\star m}\,,\qquad
 T_*(X)=\I\amalg T_+(X)\,.
\end{equation}
The first uses positive paths and the second also admits length zero. Both preserve sifted colimits, since the tensor preserves colimits separately and finite diagonals of a sifted indexing category are final.

\begin{lemma}\label{transfer}
Both categories of strict algebras admit combinatorial model structures with weak equivalences and fibrations created entrywise.
\end{lemma}

\begin{proof}
Both monads are accessible, so their algebra categories are locally presentable. For transfer from the entrywise model structure we must check relative cell complexes on free generating trivial cofibrations. We describe the pushout for any generating map~$j:K\to L$ placed at~$(a,b)$. Let~$C$ be the old algebra, with a specified map~$K\to C_{ab}$. Use~$C^+=C$ in the unital case and~$C^+=\I\amalg C$ with formal identities in the nonunital case.

Start with~$C$ and filter the pushout by the number~$r\geq 1$ of new letters. In entry~$(x,y)$ attach
\begin{equation}\label{attach}
 C^+_{xa}\otg L\otg
 (C^+_{ba}\otg L)^{\otg(r-1)}\otg C^+_{by}
\end{equation}
along the colimit of the punctured $r$-cube in which at least one copy of~$L$ is replaced by~$K$. Each such letter maps to~$C_{ab}$ and can be composed with the adjacent old factors. This gives maps to earlier stages. If no new letter remains the result belongs to~$C$, even when both exterior factors are formal identities. The maps agree on the cube by associativity and the preceding attachments.

Concatenation and multiplication of the two adjoining old factors define multiplication on the colimit. The relations used for a~$K$-letter are respected on either side by associativity. A map out is uniquely determined by its restriction to~$C$ and a map on~$L$ agreeing on~$K$, since every word must go to the indicated composite. Conversely those data extend by this rule. This proves the pushout description.

By symmetry in~$\V$, the attaching map is the iterated pushout product~$j^{\square r}$ tensored with the old factors. If~$j$ is a trivial cofibration, so is~$j^{\square r}$. The monoid axiom makes the resulting composites of pushouts weak equivalences, without any cofibrancy condition on~$C$. Filtered colimits are created on graphs by~\eqref{free}, so the same argument applies to transfinite composites. The small object argument now gives the asserted transfer.
\end{proof}

\subsection{Realizations and the free comparison}

\begin{lemma}\label{realization}
For either model structure the derived forgetful functor to~$\Q$ preserves geometric realizations.
\end{lemma}

\begin{proof}
Let~$J=\Delta^{\op}$ and write~$D$ for its free finite coproduct completion. The inclusion~$J\to D$ is fully faithful and homotopy final. In fact the comma category under a list~$([n_1],\ldots,[n_k])$ is the opposite of the category of simplices of~$\prod_i\Delta^{n_i}$. Its nerve is contractible. Appending the terminal vertex of~$\prod_i[n_i]$ to each chain gives a functor with natural maps from the identity and from the constant chain at that vertex before taking opposites. This includes the empty list.

Write~$i:J\to D$ for the inclusion and~$U$ for the derived forgetful functor. A simplicial diagram~$F$ of algebras has a left Kan extension~$\widetilde F$ along~$i$ since the localized category is presentable~\cite[Proposition 1.3.4.22]{HA}. Full faithfulness gives~$i^*\widetilde F\simeq F$. By finality the comparison we need is
\begin{equation*}
 \operatorname*{colim}_J UF
 \simeq \operatorname*{colim}_D U\widetilde F
 \longrightarrow U\operatorname*{colim}_D\widetilde F
 \simeq U\operatorname*{colim}_J F\,.
\end{equation*}
The first equivalence uses only restriction and finality. It requires no compatibility of~$U$ with left Kan extension. It remains to prove that the middle map is an equivalence.

Use projective diagram model structures. They present the corresponding functor $\infty$-categories, and ordinary colimits of projectively cofibrant diagrams compute their colimits~\cite[Propositions 1.3.4.24--25]{HA}. One may pass between all diagrams and cofibrant diagrams by functorial cofibrant replacement and its natural weak equivalence to the identity.

The pointwise tensor makes the projective model structure on~$\V^D$ monoidal with cofibrant unit. For the covariant representable~$h_s=D(s,-)$ we have
\begin{equation*}
 h_s\times h_t\cong h_{s\amalg t}\,,\qquad h_{\varnothing}\cong *\,.
\end{equation*}
Thus the pushout product of two generating maps copowered by representables is the copower of their pushout product by a representable, and the constant unit is a representable copowered by~$\one$.

A projectively cofibrant algebra diagram has projectively cofibrant underlying graph. Start with the initial algebra diagram, whose entries are initial or constant units. A projective generating cofibration is free on a graph generating cofibration copowered by a representable, since the free functor preserves coproducts into algebras. Apply~\eqref{attach} in~$\V^D$. The old entries and any formal identity summands are cofibrant by induction, so each attaching map is a cofibration by the pushout product axiom. Transfinite composition and retracts give the claim.

Finally~$D$ is sifted as an ordinary category because it has finite coproducts. Both monads in~\eqref{free} preserve these colimits, so the forgetful functors create them. A single projectively cofibrant replacement of the algebra diagram thus computes the colimit in algebras and, on forgetting the algebra structure, the colimit in graphs.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{monadic}]
The comparisons come from the same monoidal localization of graphs. Both strict forgetful functors preserve weak equivalences, so after localization they agree with their right derived functors. Their left adjoints are the derived free functors. The derived forgetful functors are conservative. Indeed every algebra is fibrant, so any morphism in the homotopy category can be represented by a strict map from a cofibrant replacement. If its underlying graph map becomes invertible, it is a weak equivalence by saturation, and Lemma~\ref{transfer} detects this in algebras.

On the $\infty$-categorical side the forgetful functors are conservative and create sifted colimits~\cite[Lemma 3.2.2.6 and Proposition 3.2.3.1]{HA}. Their free functors have the same underlying formulas~\eqref{free}. To see this, apply~\cite[Proposition 3.1.3.13]{HA} over the associative operad or its nonunital suboperad. In each allowed arity~$m$ the input orders form a free transitive symmetric group set. The groupoid of orders and relabellings is contractible, and its contribution is~$X^{\star m}$, with a term~$\I$ in arity zero only for unital algebras. This uses ordered tensor products and requires no symmetry of~$\star$.

For a cofibrant graph the map from the free $\infty$-categorical algebra to the image of the strict free algebra is induced by the inclusion of generators. On each summand it is the tensor comparison, since multiplication is concatenation. All summands compute the derived operations, so this map is an equivalence. Lemma~\ref{realization} supplies the remaining colimit hypothesis of the monadic comparison criterion~\cite[Corollary 4.7.3.16]{HA}, giving both equivalences. Monoidal localization preserves the multiplication and the nullary operation when present. This proves the asserted compatibility with forgetting units and with unit arrows.
\end{proof}

\section{The outer unit as an algebra arrow}\label{outer}

Place~$U_x$ at~$(x,x)$ and the initial $2$-category off the diagonal. The resulting matrix~$\delta U$ is a nonunital algebra, and the maps~$d_x$ assemble into a single algebra map~$\delta U\to A$. Its source is equivalent to~$\I$. One might therefore try to discard the source at once. The difficulty is that maps of nonunital algebras need not preserve units, even between algebras that admit them. We show that a square between the indicated arrows forces precisely the missing condition.

\subsection{The full subcategory of witnesses}

\begin{lemma}\label{arr}
Under the equivalence
\begin{equation}\label{arrows}
 \loc\Fun([1],\SC_O)\simeq \Fun(\Delta^1,\nuAlg(\Q))
\end{equation}
for entrywise weak equivalences at both ends, $\loc\Bcat_O$ identifies with the full subcategory~$\mathcal E$ of arrows~$u:B\to A$ for which~$B\simeq\I$ as a nonunital algebra and both actions
\begin{equation}\label{actions}
 B\star A\xrightarrow{u\star\id}A\star A\longrightarrow A\,,\qquad
 A\star B\xrightarrow{\id\star u}A\star A\longrightarrow A
\end{equation}
are equivalences.
\end{lemma}

\begin{proof}
Before the action tests, an object with diagonal witness family is just an arrow~$\delta U\to A$ of strict nonunital algebras. A square between two such arrows is precisely a map of these data. The projective arrow model structure, Proposition~\ref{monadic} and~\cite[Proposition 1.3.4.25]{HA} give~\eqref{arrows}.

Consider a strict representative whose source has underlying graph equivalent to~$\I$. Its off-diagonal entries are empty, since having no objects is invariant under biequivalence. On the diagonal the unique maps to~$\one$ are biequivalences. Indeed, the terminal object remains terminal after localization, so these maps become equivalences and the model weak equivalences are saturated. The resulting map~$B\to\I$ is strictly multiplicative, by uniqueness on the diagonal and emptiness elsewhere. Conversely every fair source has this comparison. For a diagonal source the maps in~\eqref{actions} are exactly the two action maps on entries. Since~\eqref{matrix} is homotopical, the full subcategory of strict representatives satisfying the tests is closed under weak equivalences. Any square between them is already a weak equivalence on sources.

For full faithfulness we use the three-arrow description of mapping spaces~\cite[Remark 4.18 and Theorem 4.19]{Haug}. A full subcategory closed under weak equivalences in a model category with functorial factorizations is a partial model category in the sense of that reference. Factorizations of weak equivalences, pushouts of trivial cofibrations and pullbacks of trivial fibrations used in the calculus remain in the subcategory by closure. For endpoints~$X,Y$ in it, the category of zigzags
\begin{equation*}
 X\xleftarrow{\ \sim\ }M\longrightarrow N\xleftarrow{\ \sim\ }Y
\end{equation*}
with objectwise weak equivalences fixing the endpoints is unchanged. Indeed both intermediate objects belong to the subcategory. Its nerve computes the mapping space on either side. Finally every arrow on the right of~\eqref{arrows} admits a strict representative up to equivalence, and the tests just proved place such a representative in~$\Bcat_O$ exactly when the arrow belongs to~$\mathcal E$.
\end{proof}

\subsection{Recovering quasi-units from multiplicative witnesses}

A quasi-unit in a nonunital algebra~$A$ is a map from the tensor unit to~$A$ in the underlying monoidal $\infty$-category whose two translations are homotopic to the identity. Quasi-units are unique up to homotopy when they exist. Write~$\quAlg$ for the subcategory of quasi-unital objects and morphisms preserving quasi-units~\cite[Definitions 5.4.3.1, 5.4.3.3 and Remark 5.4.3.2]{HA}. The condition on morphisms matters because~$\mathcal E$ was defined as a \emph{full} subcategory.

We can test quasi-unitality in the homotopy category because the coherent algebra arrow is already supplied by~$\delta U\to A$. A class of graph maps~$\I\to A$ alone would leave us without the arrow needed to compute the space of squares in~\eqref{squares}. The next lemma isolates the role of the tensor unit in this argument.

\begin{lemma}\label{witness}
Let~$\mathcal M$ be a monoidal $\infty$-category with tensor unit~$I$. Suppose that~$I$ is initial as a unital algebra and that~$\operatorname{End}_{\mathrm h\mathcal M}(I)$ has no idempotent other than the identity. Let~$\mathcal E_{\mathcal M}$ be the full subcategory of nonunital algebra arrows~$u:B\to A$ with~$B\simeq I$ as a nonunital algebra and both actions as in~\eqref{actions} equivalences. Target evaluation induces an equivalence
\begin{equation*}
 \mathcal E_{\mathcal M}\longrightarrow\quAlg(\mathcal M)\,.
\end{equation*}
\end{lemma}

\begin{proof}
Choose an equivalence~$s:I\to B$ of nonunital algebras. It transports the quasi-unit of~$I$ to a quasi-unit of~$B$. In~$\mathrm h\mathcal M$ the composite~$e=us$ is multiplicative, whence
\begin{equation*}
 e^2=e\,,\qquad L_e^2=L_e\,,\qquad R_e^2=R_e\,.
\end{equation*}
Here~$e^2$ uses multiplication in~$A$, and~$L_e,R_e$ are its left and right translations. The action tests make the last two idempotents invertible. They are therefore identities. Thus~$e$ is a quasi-unit, and~$u$ preserves the quasi-unit~$s$ of~$B$. Conversely, if~$u$ preserves this quasi-unit then the actions become identities after transport along~$s$, hence are equivalences.

For a square of nonunital algebras, choose~$s,s'$ as above. We claim that~$vs=s'$ in the homotopy category whenever the right square below commutes.
\begin{equation*}
\begin{array}{ccccc}
 I &\xrightarrow{\ s\ }& B &\xrightarrow{\ u\ }& A\\
   && {\scriptstyle v}\downarrow && \downarrow{\scriptstyle w}\\
 I &\xrightarrow{\ s'\ }& B' &\xrightarrow{\ u'\ }& A'\,.
\end{array}
\end{equation*}
The underlying endomorphism~$t=(s')^{-1}vs$ of~$I$ in~$\mathrm h\mathcal M$ is multiplicative. Under~$I\otimes I\cong I$, the map~$t\otimes t$ is~$t\circ t$ by the unit laws. Thus~$t=t\circ t$, so~$t=\id$. We obtain
\begin{equation*}
 w e=wus=u'vs=u's'\quad\text{in }\mathrm h\mathcal M\,.
\end{equation*}
Both vertical maps preserve quasi-units. By~\cite[Remark 5.4.3.4]{HA}, the quasi-unital subcategory is determined by this condition in the homotopy category. Every simplex of~$\mathcal E_{\mathcal M}$ therefore lies in~$\Fun(\Delta^1,\quAlg(\mathcal M))$, since all its edges, including composites, preserve quasi-units.

By the quasi-unit theorem~\cite[Theorem 5.4.3.5]{HA}, forgetting units gives an equivalence~$\Alg(\mathcal M)\simeq\quAlg(\mathcal M)$. Under it the preceding characterization identifies~$\mathcal E_{\mathcal M}$ with the full subcategory of unital algebra arrows with initial source. For two such arrows the space of squares is the homotopy pullback
\begin{equation}\label{squares}
 \Map(B,B')\mathop{\times}^{h}_{\Map(B,A')}\Map(A,A')\,,
\end{equation}
where all mapping spaces are in unital algebras. Both spaces with source~$B$ are contractible. Thus projection to~$\Map(A,A')$ is an equivalence. Every unital algebra receives a map from~$I$, so target evaluation is essentially surjective as well.
\end{proof}

The endomorphism hypothesis controls precisely the step from objects to squares. For example, in vector spaces over a field~$k$, the identity arrow~$k\to k$ satisfies both action tests. The square from this arrow to itself with both vertical maps zero is a square of nonunital algebras. Its target map fails to preserve the unit.

\begin{proposition}\label{unit}
The functor~$j_O:\GC_O\to\Bcat_O$ induces an equivalence on localizations.
\end{proposition}

\begin{proof}
In~$\Q$ the tensor unit~$\I$ is the free unital algebra on the initial graph by~\eqref{free}. Moreover~$\Map_{\Q}(\I,\I)$ is contractible, since each diagonal entry is terminal and each off-diagonal entry initial. In particular, the endomorphism condition holds already in the homotopy category of graphs. Lemma~\ref{witness} applies to the full arrow subcategory of Lemma~\ref{arr}. Under Proposition~\ref{monadic}, the composite of~$\loc j_O$ with target evaluation is precisely the equivalence~$\Alg(\Q)\to\quAlg(\Q)$, because~$j_O$ supplies the canonical unit arrow. Hence~$\loc j_O$ is an equivalence.
\end{proof}

\section{Changing the object set}\label{vary}

We now pass from the fixed-object comparisons to the full localization. There are two steps. First invert only the \emph{vertical weak equivalences}, the local equivalences over identity object functions. Then identify which changes of object set must also be inverted.

\subsection{Restriction and vertical localization}

Given~$f:O\to O'$, set~$(f^*A)_{xy}=A_{fx,fy}$ and~$(f^*U)_x=U_{fx}$. The order of operations matters for the witness arrow. If~$x\ne y$ and~$fx=fy=z$, then
\begin{equation*}
 (f^*\delta U)_{xy}=U_z\,,\qquad
 \bigl(\delta(f^*U)\bigr)_{xy}=\varnothing\,.
\end{equation*}
The second expression gives the source of the restricted witness arrow. We restrict the family before placing it on the diagonal. The strict functors~$j_O$ commute with precisely these restrictions.

\begin{lemma}\label{var}
The functor~$j:\G\to\Bcat$ induces an equivalence after vertical localization.
\end{lemma}

\begin{proof}
Both categories are Grothendieck constructions over~$\Set$ for the indicated restriction functors, which preserve vertical weak equivalences. Their fibres are partial model categories by Lemmas~\ref{transfer} and~\ref{arr}. Write~$\mathcal D$ for either category and~$\loc_v$ for vertical localization. The dual of~\cite[Proposition 4.20, Theorem 4.21 and Corollary 4.22]{Haug} gives, for~$X$ over~$O$ and~$Y$ over~$O'$,
\begin{equation}\label{fibremaps}
 \Map_{\loc_v\mathcal D}(X,Y)
 \simeq\coprod_{f:O\to O'}\Map_{\loc(\mathcal D_O)}(X,f^*Y)\,.
\end{equation}
The convention of that result also inverts local equivalences over bijections. This gives the same localization, since cartesian lifts of bijections are already isomorphisms. The map from the summand over~$f$ is composition with the cartesian lift~$f^*Y\to Y$. It commutes with~$j$, so Proposition~\ref{unit} gives an equivalence on every summand and essential surjectivity in each fibre.
\end{proof}

\subsection{Which changes of objects are inverted?}

\begin{proof}[Proof of Theorem~\ref{main}]
A strict map over~$f$ admits the factorization
\begin{equation}\label{factor}
 X\xrightarrow{\ \bar g\ }f^*Y\xrightarrow{\ c_{f,Y}\ }Y\,,
\end{equation}
where~$\bar g$ is vertical and~$c_{f,Y}$ is the cartesian lift. The original map is a local equivalence exactly when~$\bar g$ is a vertical weak equivalence. Essential surjectivity means that~$f(O)$ meets every isomorphism class of~$\hcat Y$. This is also the essential surjectivity test for~$c_{f,Y}$, which is automatically a local equivalence. Thus a map is a weak equivalence precisely when its vertical factor is a vertical weak equivalence and its cartesian factor meets this last test. After vertical localization it suffices to invert the cartesian lifts that pass the test.

For fixed~$f$ the lifts~$c_{f,Y}$ form a natural transformation on the fibre over~$O'$, with values in the total category. Both functors in this transformation preserve vertical weak equivalences. The transformation therefore descends to the localized fibre with values in the vertically localized total category. For~$Y$ in~$\Bcat_{O'}$, choose an equivalence to~$jY'$ in its localized fibre using Proposition~\ref{unit}. The arrows~$c_{f,Y}$ and~$c_{f,jY'}$ are then equivalent in the arrow category. Moreover~$\hcat$ sends vertical weak equivalences to isomorphisms of ordinary categories fixing objects, so the same subsets of~$O'$ meet all isomorphism classes for~$Y$ and~$jY'$. Finally~$c_{f,jY'}=j(c_{f,Y'})$.

It follows that the equivalence of Lemma~\ref{var} identifies the two classes of cartesian lifts up to equivalence of arrows. The universal property of localization gives~$\loc\G\simeq\loc\Bcat$. Together with Propositions~\ref{local} and~\ref{grayprop} this proves the assertion for~$K=iSj$. The same propositions and Proposition~\ref{unit} give the comparison on each fixed object set. Taking homotopy categories gives the equivalence of ordinary localizations.
\end{proof}

The coproduct in~\eqref{fibremaps} describes vertical localization only. After the second localization maps with different object functions can become homotopic. For instance, view the groupoid on two objects with a unique arrow between each pair as a Gray-category with only identity higher cells. Its projection to the terminal Gray-category is a triequivalence. The two object selections become homotopic since both are sections of this equivalence.

\paragraph{Restriction of the planar construction.}
For~$G$ on~$O'$ the canonical map
\begin{equation*}
 K_O(f^*G)\longrightarrow f^*(K_{O'}G)
\end{equation*}
is a local equivalence. Indeed, it is the vertical factor of~$K(c_{f,G})$ in~\eqref{factor}. The functor~$K$ preserves local equivalences by the definition of~$j$, the zigzag~\eqref{grayzig} and the definition of~$i$. The two word constructions can differ even for an inclusion of sets, since a word on the right may pass through objects outside the image of~$f$.

\paragraph{Representatives for arbitrary inputs.}
For~$X\in\F$ on~$O$ the zigzag~$X\leftarrow PX\to iDX$ is vertical. Proposition~\ref{unit} gives a Gray-category~$G_X$ on~$O$ equivalent under~$j$ to~$bDX$ in the localized fibre. An equivalence there is represented by a zigzag of vertical weak equivalences. Indeed, in the three-arrow description of Lemma~\ref{arr} the middle map then becomes invertible in the ambient localized arrow model category, so is a weak equivalence by saturation. Applying~$iS$ and using~$SbDX\to DX$ gives a zigzag from~$X$ to~$KG_X$. For any two such choices the mapping space from~$X$ to~$Y$ is therefore equivalent to~$\Map_{\loc\G}(G_X,G_Y)$.

\subsection{Comparison with iterated enrichment}

Let~$\W_0=\Set$ and define~$\W_{k+1}$ by $\infty$-categorical enrichment in~$\W_k$ with its cartesian product, followed by completion. This gives the iterated enrichment model of~\cite[\S6]{Haug}.

\begin{corollary}\label{tams}
There is an equivalence~$\F[W_{\mathrm{fair}}^{-1}]\simeq\W_3$. In particular this identifies the localization of fair $3$-categories with that of Tamsamani $3$-categories in the sense of~\cite[Example 6.20]{Haug}.
\end{corollary}

\begin{proof}
Apply~\cite[Theorem 5.8]{Haug} successively to sets with the trivial model structure, ordinary categories with the folk model structure, and~$\V$ with the Gray tensor. The theorem requires a left proper tractable biclosed monoidal model category satisfying the monoid axiom. The first two are cartesian model categories with all objects cofibrant. For sets the cofibrations are all maps, generated by~$\varnothing\to\one$ and the fold~$\one\amalg\one\to\one$. For categories one uses the object-injective cofibrations and categorical equivalences. In both cases the monoid axiom follows since product with any object preserves trivial cofibrations. For~$\V$ the model properties were recalled in Section~\ref{rect}. The generating cofibrations have cofibrant sources and targets because their underlying ordinary categories are free~\cite[\S3 and Theorem 4.8]{Lack2}.

The first application identifies~$\W_1$ with the localization of ordinary categories at equivalences. Its cartesian product is computed by the ordinary product. The second identifies~$\W_2$ with~$\C$ since the enriched equivalences are precisely biequivalences. The derived Gray tensor on~$\C$ is cartesian by the monoidal comparison~\eqref{grayprojection} and fibrancy of all objects.

For the third application a map from~$\one$ into a hom $2$-category in~$\mathrm h\C$ is an object up to equivalence. Indeed, the walking adjoint equivalence is a cylinder for~$\one$. The inclusion of its two endpoints is a cofibration by the free extension of underlying categories~\cite[Proposition 4.14]{Lack2}, and its collapse to~$\one$ is a biequivalence~\cite[\S6]{LackB}. Every equivalence extends to an adjoint equivalence~\cite[Lemma 5]{LackB}. Thus the enriched Dwyer--Kan tests are local biequivalence and essential surjectivity on~$\hcat$, exactly the triequivalence tests. This gives~$\loc\G\simeq\W_3$, and Theorem~\ref{main} concludes the proof.
\end{proof}


\begin{thebibliography}{Hau25}
\raggedright

\bibitem[BG17]{BG}
J.~Bourke and N.~Gurski. ``The Gray tensor product via factorisation''. In: \emph{Applied Categorical Structures} \textbf{25} (2017), pp.~603--624. \href{https://doi.org/10.1007/s10485-016-9467-6}{doi: 10.1007/s10485-016-9467-6}. Numbering as in \href{https://arxiv.org/abs/1508.07789v2}{arXiv:1508.07789v2}.

\bibitem[Hau15]{Haug}
R.~Haugseng. ``Rectification of enriched $\infty$-categories''. In: \emph{Algebraic \& Geometric Topology} \textbf{15} (2015), pp.~1931--1982. \href{https://doi.org/10.2140/agt.2015.15.1931}{doi: 10.2140/agt.2015.15.1931}. \href{https://arxiv.org/abs/1312.3881v4}{arXiv:1312.3881v4}.

\bibitem[Hau25]{HaugOp}
R.~Haugseng. ``Algebras for enriched $\infty$-operads''. In: \emph{Algebraic \& Geometric Topology} \textbf{25} (2025), pp.~3789--3811. \href{https://doi.org/10.2140/agt.2025.25.3789}{doi: 10.2140/agt.2025.25.3789}. \href{https://arxiv.org/abs/1909.10042v2}{arXiv:1909.10042v2}.

\bibitem[Koc06]{Kock}
J.~Kock. ``Weak identity arrows in higher categories''. In: \emph{International Mathematics Research Papers} \textbf{2006} (2006), Art.~69163. \href{https://doi.org/10.1155/IMRP/2006/69163}{doi: 10.1155/IMRP/2006/69163}. \href{https://arxiv.org/abs/math/0507116v3}{arXiv:math/0507116v3}.

\bibitem[Lac02]{Lack2}
S.~Lack. ``A Quillen model structure for $2$-categories''. In: \emph{K-Theory} \textbf{26} (2002), pp.~171--205. \href{https://doi.org/10.1023/A:1020305604826}{doi: 10.1023/A:1020305604826}.

\bibitem[Lac04]{LackB}
S.~Lack. ``A Quillen model structure for bicategories''. In: \emph{K-Theory} \textbf{33} (2004), pp.~185--197. \href{https://doi.org/10.1007/s10977-004-6757-9}{doi: 10.1007/s10977-004-6757-9}.

\bibitem[Lur17]{HA}
J.~Lurie. \emph{Higher Algebra}. Sept.~2017. \href{https://www.math.ias.edu/~lurie/papers/HA.pdf}{Author's manuscript}.

\bibitem[Pao25]{Paoli}
S.~Paoli. ``Weakly globular double categories and weak units''. In: \emph{Higher Structures} \textbf{9.1} (2025), pp.~269--328. \href{https://higher-structures.math.cas.cz/api/files/issues/Vol9Iss1/Paoli}{Journal version}.

\bibitem[Sim98]{Sim}
C.~Simpson. \emph{Homotopy types of strict $3$-groupoids}. 1998. \href{https://arxiv.org/abs/math/9810059v1}{arXiv:math/9810059v1}.

\bibitem[Sun26]{Sun}
Z.~Sun. \emph{Strict composition and weak object units for tricategories}. 2026. \href{https://doi.org/10.5281/zenodo.25314937}{doi:~10.5281/zenodo.25314937}.

\end{thebibliography}
\end{document}